\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Counting additions when the largest share is fixed},
 pdfauthor={William Bergamo},
 pdfsubject={Research preprint. Not peer reviewed.},
 pdfkeywords={additive complexity, support functions, tropical circuits, weighted counting}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 009 \quad / \quad RESEARCH PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} Counting additions when the\\[1mm] largest share is fixed\par}
  \vspace{3mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 20 December 2026\par}
\end{center}
\begin{abstract}
Let $Z$ be the sum of the monomials of a finite binary family. A positive
circuit may multiply and divide for free. We ask how many additions it
needs if it only has to approximate $Z$ where the largest monomial
contributes a prescribed fraction $p$ of the sum. For the flagged SAT
family on $N=5L+1$ bits, the single level $p=2^{-3L}$ already requires
$\Omega_\varepsilon(N^{\log_{100}256-\varepsilon})$ additions for
every $\varepsilon>0$, even with arbitrary finite approximation factor.
The exponent is inherited from Study~008. The new restriction on the
inputs follows from an exact criterion for every binary family. Replace
addition, multiplication and division by maximum, sum and difference.
The resulting circuit must give the correct maximum score
on the test set of directions with at least $\lceil 1/p\rceil$ winners.
Agreement there also suffices. A separate reduction reads the answer
to a three-literal SAT instance from one evaluation over four possible
input values.
\end{abstract}

\section{One prescribed fraction}

Let $E\subseteq\{0,1\}^n$ be nonempty. For positive real $X_i$ write
\[
  X^v=\prod_{i:v_i=1} X_i,\qquad
  Z_E(X)=\sum_{v\in E} X^v,\qquad
  p_E(X)=\frac{\max_{v\in E}X^v}{Z_E(X)}.
\]
At a tie the numerator counts a single monomial. For example, four
terms of equal weight give $p_E=1/4$. We give the circuit the prices
$X_i$, with a promise on $p_E$. We do not give it the identity or
the value of a largest term.

A circuit may reuse any wire and may use arbitrary positive real
constants and binary $+,\times,/$ gates. We charge only the additions.
Write $C\sim_D Z_E$ if some real $K\ge1$ satisfies
\[
        Z_E(X)/K\le C(X)\le K Z_E(X) \qquad (X\in D).
\]
A single $K$ must work throughout $D$. It may depend on
the family, length, circuit and promise. There is no bound on the number
of other gates, degrees or constant sizes. The circuit itself is finite.

The family $G_L$ of Study~008~\cite{eight} contains the all-zero word
and flagged pairs of an encoded three-literal formula and an accepting
assignment. Section~\ref{sec:words} gives the exact bit layout. Set
\[
            \alpha=\log_{100}256=\frac{4}{1+\log_2 5}>1.204 .
\]

At the level in our first result, each individual term contributes at
most one part in $2^{3L}$. Nevertheless the circuit must preserve
enough information to recover certain maxima exactly.

\newpage
\begin{theorem}[One exponentially small share]\label{th:main}
For every $\varepsilon>0$ and all sufficiently large $L$, the domain
\[
            D_L=\{X>0:p_{G_L}(X)=2^{-3L}\}
\]
is nonempty. Every circuit $C\sim_{D_L} Z_{G_L}$ uses at least
\[
            (5\lfloor L/3\rfloor+1)^{\alpha-\varepsilon}
\]
additions. In particular this gives the exponent $\alpha-\varepsilon$
in the input length $N=5L+1$ up to a constant factor.
\end{theorem}

The full-domain result in~\cite{eight} alone cannot imply the same
bound on a smaller set. In fact, a circuit can work on a whole interval
of shares and fail at the next threshold. Theorem~\ref{th:test}
identifies exactly which directions matter. We then put many words
with the same score above each relevant assignment and recover a hard
optimization problem without paying for any extra comparisons.

\subsection{The geometric test}

Use natural logarithms and write $e^x$ coordinatewise. Put
\[
 h(x)=\max_{v\in E} v\cdot x,\qquad
 W(x)=\{v\in E:v\cdot x=h(x)\},\qquad
 T_\mu=\{x:|W(x)|\ge\mu\}.
\]
The parameter $\mu=1/p$ may be any real number greater than one.
Replace each input of $C$ by its log coordinate, each positive
constant by zero and each $+,\times,/$ by $\max,+,-$, respectively.
Call the resulting function $a$. We refer to it as the tropicalization
of the circuit. Its inputs are arbitrary real vectors.

\begin{theorem}[Exact test]\label{th:test}
For every $E,C,\mu$ as above the following three properties are equivalent.
\begin{enumerate}
\item $C\sim_D Z_E$ for $D=\{X>0:p_E(X)=1/\mu\}$.
\item $a(x)=h(x)$ for every $x\in T_\mu$.
\item $C\sim_D Z_E$ for $D=\{X>0:p_E(X)\le 1/\mu\}$.
\end{enumerate}
The factors in the two approximation statements may differ.
\end{theorem}

There is no requirement on $a$ outside $T_\mu$. A point on the promised
level can have a unique winner. The test examines directions of escape
to infinity, where several competing terms must survive at leading order.

\field{Example}
Take $Z=(1+X_1)(1+X_2)$ and $C=1+X_2$. When $p_E\le1/3$,
the two omitted terms together weigh at most $2Z/3$, so $C\ge Z/3$.
For any $t>1$ take $X_1=t$ and $X_2=(t-1)/(t+1)$. Now $Z=2t$,
the largest term weighs $t$ and $Z/C=1+t$. No finite factor works
at that one share of $1/2$. The direction $(1,0)$ exposes the two
deleted words.

\subsection{Relation to earlier work}

Tropical evaluation in statistics~\cite{PS} and comparison with
the largest monomial~\cite{Bor} are classical. For $\mu=2$ the third
domain in Theorem~\ref{th:test} is the region where Purbhoo's
lopsidedness test fails~\cite{Pur}. For metric comparisons between
amoebas and tropical hypersurfaces see~\cite{AKNR}. Here we use
positive prices for every $\mu$, including higher tie counts.

Exact support functions, networks and efficient optimization are linked
in~\cite{HL,BHKLS,KKT}. Study~008 supplies the hard formulas and the
exponent in Theorem~\ref{th:main}. Our contribution is the equivalence
at one prescribed share and the transfer that retains the power bound
on this same language. In particular we make no claim of an improved
exponent for the unrestricted problem.

\section{Proof of the exact test}\label{sec:proof}

Let $s=|E|$ and put
\[
  M(x)=\frac{1}{p_E(e^x)}
      =\sum_{v\in E}\exp(v\cdot x-h(x)).
\]
If $\mu>s$, all three test sets are empty. In the remaining range the
level is attained. Indeed $M(0)=s$, and the next lemma applies to $0$.

\begin{lemma}[Moving to the level]\label{lem:tilt}
Every $x$ with $M(x)\ge\mu$ lies at bounded distance in the maximum
norm from some $x'$ with $M(x')=\mu$. The bound depends only on
$E$ and $\mu$.
\end{lemma}
\begin{proof}
Pick $y\in W(x)$ and let $\sigma_i=2y_i-1$. For $u\ge0$, the word $y$
still maximizes at $x+u\sigma$. Its lead over $v$ increases by
$u\|y-v\|_1$. Thus
\[
 M(x+u\sigma)=1+\sum_{v\ne y}\exp\big((v-y)\cdot x-u\|y-v\|_1\big)
             \le 1+s e^{-u}.
\]
Here and below such sums are over words of $E$. Choose $U\ge0$ with
$1+s e^{-U}\le\mu$ and use continuity on $[0,U]$.
\end{proof}

\begin{lemma}[Moving to a tie]\label{lem:near}
Every $x$ with $M(x)\ge\mu$ lies at bounded distance from $T_\mu$.
The bound may again depend on $E$ and $\mu$.
\end{lemma}
\begin{proof}
Set $k=\lceil\mu\rceil$ and choose $B>0$ with $k-1+s e^{-B}<\mu$.
At least $k$ distinct words have loss $h(x)-v\cdot x\le B$,
since the others contribute at most $e^{-B}$ each to $M(x)$.
Pick a winner $y$ and write $r_v=y-v$. The rows satisfy $r_v\cdot x\ge0$.
We want all the rows of loss at most $B$ to vanish while keeping every
inequality. This is a consistent homogeneous system, since zero is
feasible. Hoffman's error bound~\cite{Hof} applies. For clarity we give
the finite-dimensional argument used in the formal proof.

Fix a subset $S$ of rows whose evaluations at $x$ are bounded by $B$.
There exists a uniformly bounded $z$ with $r\cdot z=r\cdot x$ on $S$.
Indeed, restrict the row map to a complement of its kernel and use the
linear inverse on its image. The norm of this inverse is fixed once
$S$ is fixed. Write $\|z\|_\infty\le C$. If $x-z$ satisfies all the
inequalities we are done. Otherwise some row $r$ outside $S$ has
\[
               0\le r\cdot x<r\cdot z\le C\|r\|_1 .
\]
Add this row to $S$ and restart at the original $x$ with bound
$\max(B,C\|r\|_1)$. Each restart adds a row. There are finitely many
choices at each step and finitely many steps, hence a uniform bound
over all choices, including the initial $y$ and $S$. In the final
point at least the selected $k$ words tie for the maximum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:test}]
The two estimates
\[
  0\le\log Z_E(e^x)-h(x)\le\log s,\qquad
  |\log C(e^x)-a(x)|\le B_C
\]
hold everywhere. For the second, start with error zero at variables
and $|\log c|$ at a constant $c$. At products and quotients add the
incoming bounds. At a sum take their maximum plus $\log 2$.
The functions $a$ and $h$ are positively homogeneous and Lipschitz,
by their finite constructions. Thus a finite factor on a set of
prices is equivalent to boundedness of $|a-h|$ on its logarithm.

Lemma~\ref{lem:tilt} extends boundedness from the level to $M\ge\mu$.
For $x\in T_\mu$ we have $M(tx)\ge\mu$ for all $t\ge0$. Boundedness
of $t|a(x)-h(x)|$ gives equality at $x$. Conversely, equality on
$T_\mu$ gives boundedness on $M\ge\mu$ by Lemma~\ref{lem:near} and
the Lipschitz bounds. Restriction to $M=\mu$ finishes the proof.
\end{proof}

\begin{proposition}[Which levels differ]\label{prop:strict}
Let $1<\mu<\nu\le s$. The levels $1/\mu$ and $1/\nu$ admit different
sets of finite-factor circuits if and only if some direction $x$
satisfies $\mu\le |W(x)|<\nu$.
\end{proposition}
\begin{proof}
If there is no such direction the test sets coincide. Otherwise put
$G=E\setminus W(x)$, which is nonempty. Use the circuit summing the
monomials of $G$. Its tropicalization gives the maximum over $G$.
Every set of at least $\nu$ winners meets $G$, so the circuit works
at $1/\nu$. At $x$ the maximum over $G$ is strictly smaller than $h(x)$,
so it fails at $1/\mu$.
\end{proof}

\section{Recovering an optimization problem}\label{sec:words}

Write $\lambda(t)=\lceil\log_2(t+1)\rceil$. A word of $G_L$ has an
$L$-bit address, a $4L$-bit assignment and one flag bit, in that order.
Include the all-zero word. Every other accepted word must have flag one.
Its address begins with two $\lambda(L)$-bit integers, the number of
body bits to skip and the number $c$ of consecutive clauses to read.
Each clause has three literals. Each literal has one sign bit, one for
negation, and a $\lambda(4L)$-bit one-based variable index. Integers
are most significant bit first. The full header and selected interval
must fit. Every used index must belong to $[1,4L]$, and each clause
must contain a literal whose assignment bit differs from its sign.
Repetitions are allowed. Ignore all other address bits. In particular
membership is decidable in polynomial time.

For a three-literal formula $F$ with $n\le4L$ variables and $c$ clauses,
use skip zero and the first $n$ assignment bits. The prefix length is
\[
      b_L(c)=2\lambda(L)+3c(1+\lambda(4L)).
\]
Assume $b_L(c)\le L$. Prescribe this prefix and flag one. Set $u_i$
to $1$ on prescribed ones, $-1$ on prescribed zeros and $0$ elsewhere.
Let $J$ count prescribed ones. For $w\in\mathbb R^n$ write $\bar w$
for its extension by zero from the first $n$ assignment positions.
Let $S_F$ be the satisfying assignments to $F$.

\begin{lemma}[Free bits]\label{lem:copies}
Suppose $S_F\ne\varnothing$. For every $t>\sum_i|w_i|$,
\begin{align}
  h_{G_L}(tu+\bar w)&=tJ+\max_{v\in S_F}v\cdot w,\label{eq:score}\\
  |W_{G_L}(tu+\bar w)|&\ge 2^{L-b_L(c)+4L-n}.\label{eq:count}
\end{align}
\end{lemma}
\begin{proof}
A word matching the prescription has score $J$ on $u$.
A mismatch loses at least one, including for the all-zero word.
The change in the second score between any two words is at most
$\sum_i|w_i|$. Thus a matching word wins, and the parser selects
exactly $S_F$ on its active positions. Every maximizing assignment
extends independently over both unused tails. All extensions are
distinct and have the same score.
\end{proof}

\begin{theorem}[One score for SAT]\label{th:decision}
Let $F$ be any three-literal formula with $n$ variables and $c$ clauses.
Suppose $n+c+1\le4L$, $b_L(2c)\le L$ and
\[
             1<\mu\le 2^{L-b_L(2c)+4L-(n+c+1)} .
\]
From $F,L$ construct a direction $v\in\{-2,0,1,2\}^{5L+1}$ and an
integer $J'$ independently of $C$. For every circuit achieving a
finite factor for $G_L$ at $p_{G_L}=1/\mu$, its tropicalization obeys
\[
                  a(v)=2J'+\mathbf 1\{F\text{ is satisfiable}\}.
\]
\end{theorem}
\begin{proof}
Introduce a bit $z$ and one bit $b_i$ per clause. Replace
$A_i\vee B_i\vee D_i$ by the pair
\[
          (\neg z\vee A_i\vee b_i),\qquad
          (\neg b_i\vee B_i\vee D_i).
\]
Call the new formula $H$. Setting all variables to zero satisfies it.
With $z=1$, eliminating $b_i$ recovers the original clause. Indeed
$A_i$ true allows $b_i=0$, and otherwise $b_i=1$ is forced.
Thus the largest feasible value of $z$ is the desired indicator.

Use the prefix for $H$ with $z$ first in the assignment. Let $J'$
count its prescribed ones including the flag. Take $v=2u+\bar e_z$,
where $e_z$ is the unit coordinate for $z$. The two supports are
disjoint. Lemma~\ref{lem:copies} gives the claimed score with at least
$\mu$ winners in both cases. Apply Theorem~\ref{th:test}. The vector
$v$ is an input to $a$. There is no need to evaluate $C$ at $e^v$ or
to find any point on the promised level.
\end{proof}

\section{Counting additions on the level}\label{sec:lower}

A homogeneous network may take arbitrary real linear combinations of
its inputs and earlier outputs for free. It pays one unit per rectifier
$[b]_+=\max(0,b)$. The final output is a linear combination. Since
$\max(b,c)=c+[b-c]_+$, a circuit with $q$ additions gives a network
for $a$ with at most $q$ rectifiers. Sharing is preserved.

\begin{lemma}[Transfer at no extra cost]\label{lem:transfer}
Under the hypotheses of Lemma~\ref{lem:copies}, let
$1<\mu\le 2^{L-b_L(c)+4L-n}$. Any circuit using $q$ additions and
achieving a finite factor on the level $1/\mu$ for $G_L$ gives a
homogeneous network with at most $q$ rectifiers computing
$w\mapsto\max_{v\in S_F}v\cdot w$ on all of $\mathbb R^n$.
The level is nonempty.
\end{lemma}
\begin{proof}
The winner count in~\eqref{eq:count} gives $M\ge\mu$ there, so
Lemma~\ref{lem:tilt} gives nonemptiness. For each fixed $w$,
Theorem~\ref{th:test} and~\eqref{eq:score} give
\begin{equation}\label{eq:line}
            a(tu+\bar w)=tJ+\max_{v\in S_F}v\cdot w
                    \qquad (t>\textstyle\sum_i|w_i|).
\end{equation}
Substituting a computed norm for $t$ could cost additional rectifiers.
Instead use the following residual computation~\cite[Section 2]{eight}.

For each wire $b$ of the network for $a$ construct a residual wire $b'$.
For each fixed $w$ and all sufficiently large $t$ we require
\[
           b(tu+\bar w)=t b(u)+b'(w)
\]
The inputs have
residuals $\bar w_i$. Linear combinations carry over directly. For a
rectifier on $b$, use $b'$ if $b(u)>0$, zero if $b(u)<0$ and $[b']_+$
if $b(u)=0$. These choices depend only on $u$ and the network. The
identity follows by induction, including when a wire is reused.
Comparing the two affine expressions for the output at two sufficiently
large values of $t$ in~\eqref{eq:line} identifies the residual as
the required maximum.
\end{proof}

\subsection{The input from Study 008}

We specify the intermediate result we need. This avoids applying an
all-prices conclusion to a circuit satisfying a weaker promise.

\begin{lemma}[Hard formulas from Study 008]\label{lem:hard}
For every $\varepsilon>0$ and all sufficiently large $m$, there exists
a satisfiable formula $F$ on $4m$ variables with $c$ three-literal
clauses and $b_m(c)\le m$ such that every homogeneous network computing
the support function of $S_F$ has at least $(5m+1)^{\alpha-\varepsilon}$
rectifiers.
\end{lemma}
\begin{proof}
We extract the formula before pinning the outer address in
\cite[Sections 3--7]{eight}. Here are the details of the interface.
At an internal scale $j$ divisible by $100$, the construction gives
a binary table, a report map on its bits, and a test for a prescribed
report. With $a_0$ table bits and $z$ clauses including those fixing
the report, the bounds there are
\[
   1+a_0+z\le A j^{180}100^j,\qquad
   \ell u_0\ge 256^j
\]
for an absolute $A$. The report takes at most $2^{a_0-u_0-R}$ values
for the block parameters $\ell,u_0,R$ of that construction. A common
report therefore has at least $2^{u_0+R}$ preimages. Their differences
annihilate all the measurement directions, since the report fixes
the measurements. The block bound in \cite[Section 3]{eight} with the
direction system constructed there gives $\ell u_0$ rectifiers for
the support function of this set of preimages.

Choose $\eta>0$ with
$\max(0,\alpha-\varepsilon)(\log 100+\eta)<\log 256$ and take
\[
   j=100\left\lfloor\frac{\log(5m+1)}
                       {100(\log 100+\eta)}\right\rfloor .
\]
Then $256^j\ge(5m+1)^{\alpha-\varepsilon}$ eventually. Both index
widths are $O(j)$, and the slack $e^{\eta j}$ dominates every fixed
power of $j$. Hence $a_0+3z\le4m$ and $b_m(z)\le m$ eventually.

Use the clauses for the chosen report. Each auxiliary wire that occurs
in a clause needs at most one variable, so $3z$ extra variables suffice.
Unused variables are free. The certificate construction
\cite[Section 7]{eight} ensures that the projection of the satisfying
assignments onto the table bits consists of exactly those preimages.
In one direction the true wire values provide an extension. In the
other the clauses force the report. In particular the formula is
satisfiable. Extending an objective on the table by zeros would turn
any network for $S_F$ into a network for the preimages with no extra
rectifiers. This proves the bound. The formal proof checks the input
estimates through the imported construction, with no hard-formula
hypothesis in the final theorem.
\end{proof}

\newpage
\subsection{How small a share can be used?}

\begin{theorem}[Range of levels]\label{th:range}
Fix $\varepsilon>0$. For every sufficiently large $m$, suppose $L,r$
are positive integers with
\[
   rm\le L,\qquad \lambda(L)\le r\lambda(m),\qquad
   \lambda(4L)\le r\lambda(4m).
\]
Choose any one real $\mu$ with
\begin{equation}\label{eq:range}
            1<\mu\le 2^{L-rm+4L-4m}.
\end{equation}
The level $p_{G_L}=1/\mu$ is attained. Every circuit achieving a
finite factor on that level uses at least $(5m+1)^{\alpha-\varepsilon}$
additions.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:hard} at $m$. Re-encode its formula at $L$,
keeping the same $4m$ active variables. Its new address length is
$b_L(c)\le r b_m(c)\le rm$. The two free tails have total length
at least $L-rm+4L-4m$. Lemma~\ref{lem:transfer} gives the claim.
\end{proof}

\begin{corollary}[Dyadic levels]\label{cor:dyad}
With the same lower threshold on $m$, let $r\ge1$ be an integer,
$rm\le L\le m^r$, and $(r+4)m+1\le d\le5L$ an integer.
The conclusion holds at $p_{G_L}=2^{d-(5L+1)}$.
\end{corollary}
\begin{proof}
Since $L\le m^r<2^{r\lambda(m)}$ and $4L\le(4m)^r<2^{r\lambda(4m)}$,
the widths fit. The range of $d$ gives~\eqref{eq:range}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Take $m=\lfloor L/3\rfloor$, $r=2$, $d=2L+1$. Then
$2m\le L\le m^2$ for $L\ge12$, and $6m+1\le d\le5L$.
Substitute in Corollary~\ref{cor:dyad}.
\end{proof}

For example, fix $0<\delta<1$ and let $N^\delta\le d\le N-1$.
Choose a fixed integer $r>1/\delta$ and take
$m=\lfloor(d-1)/(5r+4)\rfloor$. Then $rm\le L\le m^r$
eventually, and $m$ is proportional to $d$. Thus the finite bound
also gives $\Omega_{\delta,\varepsilon}(d^{\alpha-\varepsilon})$
throughout this range. Each length requires success at only the one
chosen share.

\section{Interpretation and verification}

\field{Uniform decision implication}
Let $N=5L+1$. Suppose a polynomial-time algorithm on unary $L$ emits
a polynomial-size circuit with positive binary rational constants
that works at $p_{G_L}=2^{d-N}$ for every sufficiently large $L$.
Assume $N^\delta\le d\le N-1$ for some fixed $0<\delta<1$.
The generator need not output $d$ or the approximation factor.

For a three-literal SAT instance of bit length $s$, renumber the
variables and set $L=s^a$ for a fixed positive integer $a$ with
$a\delta>2$. The guarded formula uses $O(s)$ positions and its
prefix takes $O(s\log L)$ bits. Including its flag these consume
at most $d$ bits for large $s$. Thus the hypotheses of
Theorem~\ref{th:decision} hold with $\mu=2^{N-d}$. Compute the
tropicalization once at the stated direction. The constants become
zero. Starting with absolute input at most two, each gate at most
doubles the largest absolute integer so far. The bit lengths are
linear in the circuit size, so the evaluation is polynomial time.
Finitely many small cases can be handled directly. By the
NP-completeness of three-literal SAT~\cite{CL}, such a generator
implies $\mathsf P=\mathsf{NP}$.

\newpage
\field{The converse from prior work}
Under $\mathsf P=\mathsf{NP}$, threshold queries and binary search
give polynomial-time evaluation of $h_{G_L}$ on integer objectives.
Indeed the objective lies between zero and the sum of absolute input
entries and a word certifies any lower threshold. The support function
is continuous piecewise linear, positively homogeneous, with binary
slopes. Corollary~1.2 of~\cite{BHKLS} gives uniform polynomial-size
$\max,+,-$ circuits with constant zero. Replace these gates by
$+,\times,/$ and zero constants by one. The estimates in
Section~\ref{sec:proof} now give some finite factor everywhere.
For the stronger all-prices factor two, one can instead invoke
Study~005~\cite[Theorem 1.2]{five} at fixed precision. Neither direction
settles $\mathsf P$ versus $\mathsf{NP}$.

\field{What is checked}
The accompanying Lean proofs cover Theorems~\ref{th:main},
\ref{th:test}, \ref{th:decision} and~\ref{th:range},
Proposition~\ref{prop:strict}, Corollary~\ref{cor:dyad} and the
intervening lemmas. They use the actual parser and charged circuit
model of Study~008. A separate Lean statement writes the promise as a
maximum of products divided by their sum. The asymptotic example
following Corollary~\ref{cor:dyad} and the complexity interpretation
in this section are written deductions. The project does not formalize
Turing machine uniformity, NP-completeness or the cited upper bounds.

\field{Contributions and status}
William Bergamo set the research direction, developed the prompts,
steered the investigation and selected the questions and verification
criteria. OpenAI Astra assisted with the arguments, formalization,
literature review, finite checks and writing. This research preprint
has not been peer reviewed.

\end{document}